\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1.12in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\C}{\mathbb C}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\one}{\mathbf 1}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\proj}[1]{|#1\rangle\langle#1|}
\newcommand{\HH}{\mathsf H}
\title{A zero-capacity qubit channel raises the quantum\\capacity of the four-dimensional platypus channel}
\author{John Tripodo}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let \(M_4\) be the four-dimensional platypus channel with flat qutrit
environment, and let \(A_{1/2}\) be qubit amplitude damping at damping probability
\(1/2\). We prove the unconditioned operational bounds
\(Q(M_4)\le 0.596588\), \(Q(A_{1/2})=0\), and
\(Q(M_4\otimes A_{1/2})>0.6039\) qubits per joint invocation.
Thus their quantum capacities are strictly superadditive, with excess
greater than \(0.007312\) qubits per use of each factor.
The converse is uniform over all complex entangled block inputs and all
finite trace-preserving encoders and decoders. A weighted finite exact
projective design compresses active qutrits to planes at a certified entropy
cost. A three-letter joint input gives a strictly larger single-use
coherent information. Disjoint phase bins, spectral typicality and a
complete physical decoder yield unconditioned Bell fidelity tending to one
at every positive rate below that witness, without invoking a generic
quantum coding theorem. We do not claim exact values for
the four-dimensional channel or its product.
\end{abstract}

\section{The distinction between information and capacity}
A channel with zero quantum capacity can increase the rate at which
another channel transmits quantum information. Here a qubit channel
helps a four-dimensional channel whose environment has dimension three.
The obstacle is the separate capacity of the latter channel. A joint
code must beat what that channel could do alone with entangled inputs
across arbitrarily many uses.

\paragraph{Earlier results and dimensions.}
Write \(d\) for the environment dimension of the flat platypus channel
\(M_{d+1}\). Leditzky, Leung, Siddhu, Smith and Smolin introduced this
family and proved \(Q(M_{d+1})\le\log_2(1+1/\sqrt d)\)
\cite[Theorem~4]{zoo}. For the original qutrit family, including
\(M_3\), their comparisons with qubit erasure and amplitude-damping
channels exhibited gains in one-use coherent information. In those
comparisons the step to capacity relied on spin alignment
\cite[Supplemental Material]{nonadd}. The photonic experiment
of Guo et al.\ \cite{Guo} also concerns coherent information for \(M_3\).

For \(M_{d+1}\) paired with a \(d\)-dimensional erasure channel,
Leditzky et al.\ \cite{nonadd} proved unconditional capacity
superadditivity for every fixed erasure probability in \((0,1)\) and
sufficiently large \(d\). Their numerical comparison with the separate
upper bound first certifies a gain at \(d=4\) and erasure probability
\(1/2\), hence for \(M_5\) with a four-dimensional erasure input
\cite[Supplemental Material, Eqs.~(85)--(87)]{nonadd}.

Wu, Zhao and Ma \cite{WZM} treat generalized platypus channels with
\(d\)-dimensional erasure and multilevel damping assistants. Their
Theorem~3 gives an erasure criterion with largest weight at most
\(3-2\sqrt2\) for sufficiently large \(d\). The flat \(M_4\) has
largest weight \(1/3\) and fails that criterion. Their sharper erasure
comparison includes \(M_5\). For flat channels their damping comparison
in Fig.~3(c) reports a capacity gain starting at \(d=5\) (\(M_6\)),
while the one-use comparison starts at \(d=2\). These thresholds
describe those tests, not impossibility results. Neither comparison
certifies a capacity gain for \(M_4\), for which their matched assistant
would have dimension three.

\paragraph{Contribution.}
We certify strict operational capacity superadditivity for \(M_4\)
with a \emph{two-dimensional} half-damping assistant by proving an
all-block converse for \(M_4\) without assuming its additivity.
The earlier heterogeneous result \cite{prior} determines the capacity
of the original qutrit family and bounds the defect for a single
\(M_4\) among such factors. It leaves \(Q(M_4)\) undetermined.

\paragraph{Channel conventions.}
With receiver written first, define the Stinespring isometries
\begin{align}
 V\ket 0&=\frac1{\sqrt3}\sum_{j=0}^2\ket j_B\ket j_E,
 & V\ket{j+1}&=\ket3_B\ket j_E\quad(0\le j\le2),\label{eq:m4}\\
 W\ket0&=\ket0_{B'}\ket0_{E'},
 & W\ket1&=\frac{\ket1_{B'}\ket0_{E'}+\ket0_{B'}\ket1_{E'}}{\sqrt2}.
 \label{eq:damp}
\end{align}
The receiver channels are obtained by discarding \(E,E'\), respectively.
We call the resulting maps \(M_4\) and \(A_{1/2}\).
A joint tick uses \(V\otimes W\), not two uses of either channel.
An operational code of size \(K\) comprises trace-preserving completely
positive encoder and decoder maps, tested with half of
\(\ket{\Phi_K}=K^{-1/2}\sum_{i=1}^K\ket{ii}\).
The success score \(F\) is the unconditional probability of the
\(\proj{\Phi_K}\) test after encoding, channel and decoding.
A rate is achievable if a sequence of such codes with \(F_n\to1\) has
\(\liminf_n n^{-1}\log_2 K_n\) at least that rate. The capacity \(Q\)
is the supremum of achievable rates.

\begin{theorem}[Operational superadditivity]\label{thm:main}
For the literal channels \eqref{eq:m4}--\eqref{eq:damp},
\[
 \boxed{Q(M_4\otimes A_{1/2})>
 Q(M_4)+Q(A_{1/2})+0.007312.}
\]
In fact \(Q(M_4)\le596588/10^6\), \(Q(A_{1/2})=0\), and
\(6039/10^4\) is an achievable rate for the product.
There is also an achievable rate strictly greater than \(6039/10^4\).
\end{theorem}

\begin{center}
\begin{tabular}{@{}lrl@{}}\toprule
Separate \(M_4\) & \(\le .596588\) & all complex inputs and all lengths\\
Separate \(A_{1/2}\)& \(0\) & self-complementary\\
Joint \(M_4\otimes A_{1/2}\)& \(>.6039\) & physical codes, no postselection\\
\midrule
Certified gain& \(>.007312\) & per joint invocation\\
\bottomrule
\end{tabular}
\end{center}
The transposition bound \(\log_2(1+1/\sqrt3)\approx0.657503\)
exceeds our joint witness by more than \(0.05\) bits. Theorem~\ref{thm:upper}
lowers the separate ceiling enough to reverse this comparison.
Entropies in the proofs are in nats. Rates are in qubits per invocation.

\paragraph{Conditional scale of the gain.}
The one-use maximum \(\max_a V_3(a)/\log 2\) is approximately
\(0.55146309\) qubits \cite[Supplemental Material, Eqs.~(51)--(53)]{nonadd},
with \(V_3\) defined below. \emph{If} \(M_4\) were additive, the
witness in Section~4 would give a lower bound on the excess of about
\(0.60394036-0.55146309=0.05247727\) qubits per joint invocation.
Additivity is unproved here, and the joint witness need not be optimal.
The unconditional guarantee is the one in Theorem~\ref{thm:main}.

\section{All-use converse: compressing active qutrits}\label{sec:upper}
For \(n\) uses of \(M_4\), pinch each input between its inactive line
\(\C\ket0\) and active subspace \(\C^3\).
The environment is unchanged, while the receiver is pinched between the
corresponding orthogonal output flags; concavity of entropy under this
unitary average cannot decrease the coherent information.
The inactive/active patterns form a law \(m=(m_S)_{S\subset[n]}\).
On each active set \(S\), the environment receives an arbitrary density
\(\sigma_S\) on its active tensor factors, and off \(S\) it receives the
flat reset. The receiver entropy is independent of \(\sigma_S\).
Thus the coherent-information objective becomes
\begin{equation}
 \mathcal I(m,\sigma)=\HH(m)+\sum_S m_S(n-|S|)\log3-S(X),
 \quad X=\sum_S m_S\,\sigma_S\otimes(\one/3)^{S^c}.
 \label{eq:sector}
\end{equation}
Here \(S(\rho)=-\Tr\rho\log\rho\), binary entropy is \(h(t)=-t\log t-(1-t)\log(1-t)\),
and the zero terms are interpreted by continuity. The reduction does not
assume product inputs or a product sector law. Put \(a_j=\sum_{S\ni j}m_S\)
and
\[
 x=(1+2a)/3,\quad y=(1-a)/3,\qquad
 V_3(a)=h(a)+(1-a)\log3+x\log x+2y\log y .
\]
It is the aligned one-site value at active mass \(a\), and it is concave
as conditional entropy of the activation bit given the environment letter.

\subsection{The finite effect law}
Choose an exact \emph{finite weighted} ensemble of unit vectors \(v_\ell\in\C^3\),
weights \(w_\ell\ge0\), \(\sum_\ell w_\ell=1\), such that all projective
moments to degree \(512\) agree with Haar moments. Such an ensemble exists:
represent the finitely many real and imaginary polynomial moments of
the unit sphere as a continuous vector-valued map on a compact set and use
the finite-dimensional convex hull theorem on its Haar average.
For \(p_\ell=|\langle v_\ell,\psi\rangle|^2\) and any unit \(\psi\),
\[
 \sum_\ell w_\ell p_\ell^m=\frac{2}{(m+1)(m+2)}\quad(1\le m\le512).
\]
Indeed the squared overlap of a Haar qutrit vector with a fixed axis
has density \(2(1-p)\) on \([0,1]\).
In particular the positive operators
\[
 M_\ell=\frac32(\one-\proj{v_\ell}),\qquad \sum_\ell w_\ell M_\ell=\one
\]
have rank two. The POVM effects are \(w_\ell M_\ell\). No sampling approximation or asymptotic number of design
points is used. The companion formal development constructs a finite exact
moment law by finite radial quadrature and cyclic phases.

Let \(\varphi(t)=t\log t\), with \(\varphi(0)=0\). For all pure \(\psi\) and,
by convexity, all qutrit densities \(\rho\), we have
\begin{equation}
 \sum_\ell w_\ell\,\varphi(\Tr M_\ell \rho)
 \ \le\ \delta_N:=\log(3/2)-\frac13+
 \frac{2}{(N+1)(N+2)(N+3)},\qquad N=511.\label{eq:cost}
\end{equation}
To see this, bound
\((1-p)\log(1-p)\le-\sum_{j=1}^{N}(p^j-p^{j+1})/j\),
continuously also at \(p=1\). The moment identity gives
\(\frac32\,\mathbb E[(p^j-p^{j+1})/j]=6/[j(j+1)(j+2)(j+3)]\).
The sum telescopes to \(1/3-2/[(N+1)(N+2)(N+3)]\),
while \(\mathbb E[\frac32(1-p)]=1\). This proves \eqref{eq:cost}.

\subsection{One-site compression lemma}
\begin{lemma}\label{lem:step}
Fix a site \(j\). There is a finite randomized transformation of sector
configurations into configurations whose active states at \(j\)
are supported on one common plane per realized branch.
All sector probabilities, hence the active masses at every site, are
preserved on average, and the expected coherent information is at least
\(\mathcal I(m,\sigma)-a_j\delta_N\).
Previously imposed common plane restrictions at other sites survive.
\end{lemma}
\begin{proof}
If \(a=a_j=0\), do nothing; any plane works.
Otherwise write \(\rho_S\) for the site-\(j\) marginal of active sector \(S\).
Set \(z_{\ell S}=\Tr M_\ell\rho_S\) and
\(t_\ell=a^{-1}\sum_{S\ni j}m_Sz_{\ell S}\).
Then \(\sum_\ell w_\ell t_\ell=1\).
Sample branch \(\ell\) with probability \(w_\ell t_\ell\), omitting
zero-probability branches. For \(S\ni j\) use the normalized filtered sector
\((M_\ell^{1/2}\otimes\one)\sigma_S(M_\ell^{1/2}\otimes\one)/z_{\ell S}\)
with weight \(m_S z_{\ell S}/t_\ell\); leave inactive sectors unchanged.
If a filtered sector has zero mass its density is immaterial.
This preserves every sector mass on average. It retains the same active mass
at the sampled site and does not enlarge other sites' supports.

It remains to compare environment entropy. Because the reset at \(j\) is flat,
factor the inactive terms as \(\one\otimes B\) and stack square-root
columns of the active positive terms in \(Z\), obtaining
\(X=\one\otimes B+ZZ^*\).
The new matrix is
\(X_\ell=\one\otimes B+(A_\ell\otimes\one)ZZ^*(A_\ell\otimes\one)\),
where \(A_\ell^2=M_\ell/t_\ell\). For \(s>0\), factor the determinant and
apply Sylvester's identity:
\[
 \det(\one+sX_\ell)
 =\det(\one\otimes(\one+sB))
 \det\left(\one+s Z^*[(M_\ell/t_\ell)\otimes(\one+sB)^{-1}]Z\right).
\]
The second factor is a positive definite matrix determinant with its
argument affine in \(M_\ell/t_\ell\).
If \(t_\ell=0\), the corresponding \(M_\ell^{1/2}\otimes\one\)
annihilates all positive-mass active columns of \(Z\); the corresponding
affine contribution is zero. Therefore the mean of these arguments,
under probabilities \(w_\ell t_\ell\), agrees exactly with the argument
for \(X\). Concavity of log determinant gives
\(\log\det(\one+sX)\ge\mathbb E\log\det(\one+sX_\ell)\).
Since all states have trace one, integrate this against \(ds/s^2\)
after subtracting the common term \(s/(1+s)\); the scalar identity
\[
 x-x\log x=\int_0^\infty
 \frac{\log(1+sx)-sx/(1+s)}{s^2}\,ds
\]
gives \(S(X)\ge\mathbb E S(X_\ell)\), including zero eigenvalues.

The receiver's linear reset term is preserved in expectation.
The remaining entropy loss \(\HH(m)-\mathbb E\HH(m^\ell)\)
is mutual information between the sector and the branch. Direct
substitution gives exactly
\[
 \sum_{S\ni j}m_S\sum_\ell w_\ell\varphi(z_{\ell S})
      -a\sum_\ell w_\ell\varphi(t_\ell)\le a\delta_N,
\]
by \eqref{eq:cost} and Jensen's inequality for \(\varphi\).
This proves the assertion.
\end{proof}

\subsection{The terminal plane inequality}
Iterate Lemma~\ref{lem:step}. Inside any realized terminal branch, each
site has a fixed plane common to every positive-mass active sector.
These planes may differ between sites and realized branches, but no
sector in a single terminal branch gets its own separate plane.
The following specialization of the plane argument in \cite{prior}
bounds such a configuration by
\(\sum_j V_3(a_j^{\rm term})\), with arbitrary correlated sector laws.
We give the argument here.
Decompose each inactive flat qutrit reset into its in-plane qubit
reset of mass \(2/3\) and the perpendicular flag of mass \(1/3\).
Conditional on the pattern of flags, the inside sites carry a
qubit-environment sector mixture, with inactivity marginals \(\alpha_i\).
Appendix~\ref{app:weighted} proves the weighted qubit Gibbs bound of
\cite{prior} for arbitrary positive weights and joint sector laws. It gives
the fixed-marginal upper bound
\[
 \sum_i \big[h(\alpha_i)+\alpha_i\log 2-
             h(1-\alpha_i/2)\big].
\]
This is the same weighted bound with the dual weight chosen at the
single-site stationary point \(1-\alpha_i/2\); the endpoint cases follow
by continuity. Indeed writing
\(b(u)=\sqrt{u(1-u)}\), the weighted bound is
\(\HH(A)+\sum_i\alpha_i\log d_i-S(E)
 \le \sum_i\log\max_{1/2\le u\le 1}(u+d_i b(u))\).
Choose \(d_i=\alpha_i x_i/[(1-\alpha_i)b(x_i)]\),
\(x_i=1-\alpha_i/2\). The flag entropy from the receiver cancels by the chain
rule, since only inactive sites can carry the perpendicular flag.
Apply Jensen to the concave fixed-marginal qubit value in every flag
class. For inactivity \(p_i\) at a site the in-plane mass is \(1-p_i/3\)
and the conditional inactivity is \((2p_i/3)/(1-p_i/3)\);
the resulting single-site expression is exactly \(V_3(1-p_i)\).
Thus the claimed terminal bound does not presume a product sector law,
and no receiver is given the environment flag.

Averaging over all compression steps, earlier active masses are
martingales and \(V_3\) is concave. Hence
\begin{equation}
 I_c(\rho,M_4^{\otimes n})\le
 \sum_{j=1}^n[V_3(a_j)+\delta_N a_j].
 \label{eq:alluse}
\end{equation}
For the uniform ceiling in Theorem~\ref{thm:upper} the formal proof
uses a shorter argument. Choose a positive-weight branch at each step
on which \(\mathcal I+\delta_N\sum_{j\ {\rm processed}}a_j\) does not
decrease. Such a branch exists by Lemma~\ref{lem:step}. The terminal
value is at most \(\sum_j[V_3(a_j^{\rm term})+\delta_N a_j^{\rm term}]\).
Maximizing each summand suffices for the uniform bound. Individual
branches can change other sites' masses, so \eqref{eq:alluse} at the
original marginals uses the averaging argument above.
No actual channel use performs this compression; it is a converse argument.

\subsection{Rational certification of the scalar ceiling}
For \(A=e^{\delta_N}\), \(x=(1+2a)/3\), \(y=(1-a)/3\), rewrite the single-site
entropy as a weighted sum of logarithms of \(Ax/a\) and
\(3(xy^2)^{1/3}/(1-a)\). Jensen gives
\[
 V_3(a)+\delta_Na\le
 \log\big(Ax+3(xy^2)^{1/3}\big).
\]
Take \(R_0=151213605/10^8\) and
\(\bar A=1074796982/10^9\).
The exact rational certificates are
\[
 A\le \bar A,\qquad (R_0-\bar A)R_0^2\ge1,\qquad
 \log R_0< (596588/10^6)\log2 .
\]
The first follows by bounding
\(\exp(1/3-2/(512\cdot513\cdot514))\) below by its nine-term Taylor sum.
The second is rational arithmetic. The third follows from upper and lower
bounds on the power series
\(\log[(1+t)/(1-t)]=2\sum_{j\ge0}t^{2j+1}/(2j+1)\).
Then AM--GM applied to \((R_0-A)x,R_0y,R_0y\) gives
\(Ax+3(xy^2)^{1/3}\le R_0\).
This proves the following uniform, strict entropy bound.
\begin{theorem}\label{thm:upper}
For every \(n\ge1\) and \emph{every} complex density \(\rho\) on
\((\C^4)^{\otimes n}\),
\[
 I_c(\rho,M_4^{\otimes n})<n(596588/10^6)\log2.
\]
\end{theorem}
The certificate is particularly useful because it does not require the
optimal input or an exact all-use additivity theorem.

\section{A weak operational converse without an assumed coding identity}
\begin{lemma}\label{lem:conv}
Suppose every input of an \(n\)-use channel has coherent information at most
\(nC\log2\). For any finite complete Kraus encoder \(L_a\) and decoder \(D_b\)
with code dimension \(K\) and Bell score \(F\ge1-\epsilon\),
\(0\le\epsilon\le1/2\), one has
\[
 (1-2\epsilon)\log K\le nC\log2+h(\epsilon).
\]
\end{lemma}
\begin{proof}
The unconditional accepted score is the average of the normalized pure
encoder branches, with weights \(\Tr(L_a^*L_a)/K\). Select a positive
weight branch with at least the average score. This is solely a
proof witness, not a measurement in the physical code.
On this branch the predecoder state \(\omega_{RB}\) has a pure extension
\(RBE\). Its reference marginal need not be flat. The relative entropy
\[
 D(\omega_{RB}\Vert \one_R/K\otimes\omega_B)
 =\log K+S(B)-S(E)
\]
is at most \(\log K+nC\log2\).
Data processing by the decoder and the binary Bell test gives a lower bound
\(D_{\rm bin}(f\Vert K^{-2})\ge 2(1-\epsilon)\log K-h(\epsilon)\),
since the test probability on \(\one_R/K\otimes\omega_{\rm out}\) is exactly
\(K^{-2}\), and the accepted score on the selected branch is
\(f\ge1-\epsilon\).
The case \(K=1\) is immediate. Comparing the bounds proves the lemma.
\end{proof}
Theorem~\ref{thm:upper} and Lemma~\ref{lem:conv} imply
\(Q(M_4)\le .596588\) under the operational definition.
The isometry \(W\) is symmetric under exchange of receiver and environment;
this remains true for every tensor power, so the two entropies coincide for
every input. Apply Lemma~\ref{lem:conv} with \(C=0\) to infer
\(Q(A_{1/2})=0\), since the trivial size-one code always exists.

\section{An explicit three-letter joint witness}
The joint input is the density
\begin{equation}
 \begin{aligned}
 \rho&=\frac{535}{1000}\proj0\otimes
       \begin{pmatrix}884/1000&0\\0&116/1000\end{pmatrix}
       +\frac{465}{1000}\proj{\psi},\\
 \ket\psi&=\sqrt{733/1000}\ket{1,0}
                 +\sqrt{267/1000}\ket{2,1}.
 \end{aligned}
 \label{eq:witness}
\end{equation}
Here \(\proj0\) denotes the inactive \(M_4\) input state; the three pure
preparations are orthonormal. Denote the receiver and environment output
densities by \(\tau_B,\tau_E\) and their entropy difference by \(G\) (nats).

Set \(a=465/1000\), \(p=116/1000\), \(s=267/1000\), \(b=(1-a)/3\),
\(u=1-p/2\), \(v=p/2\). From the original isometries their spectra are
particularly simple:
\[
 \operatorname{spec}\tau_B=(bu,bv,bu,bv,bu,bv,a(1-s/2),as/2).
\]
For the environment there are four diagonal eigenvalues
\(bu+as/2,bv,bu,bv\), and two eigenvalues of
\[
 \begin{pmatrix}
 bu+a(1-s)&a\sqrt{(1-s)s/2}\\
 a\sqrt{(1-s)s/2}&bv+as/2
 \end{pmatrix}
\]
in the coordinates \((0,0),(1,1)\).
This is a literal product-channel calculation, not an optimization over
an assumed degradable model. The environment outputs for \(\ket{0,0}\) and
\(\ket\psi\) do not commute, although the receiver outputs are diagonal.

Using rational square-root enclosures and the logarithm series above,
one obtains the strict numerical certificate
\begin{equation}\label{eq:G}
 0.6039\log2<G=S(\tau_B)-S(\tau_E)<\log2.
\end{equation}
The value is about \(0.60394036169237\) bits.
An independent rational-arithmetic checker reproduces both
\eqref{eq:G} and the scalar converse bound, with no floating-point
decision in their strict comparisons.

\section{Direct physical codes from the witness}
We give a direct proof of the coding implication of \eqref{eq:G}.
The ordinary quantum coding theorem \cite{Devetak} could supply an
achievable rate from this input; instead we specify the finite-code
construction so that the particular achievability theorem is independently
verifiable. The phase-bin argument is an instance of the familiar
decoupling method \cite{decoupling}, specialized to the actual three letters.

\subsection{The finite average}
Let a \(D_0\)-dimensional parent subspace have basis indexed by \(x\), and
let \(F_{xy}\) be environment blocks of a completely positive map
(possibly cut only for analysis). Its uniform parent-reference state is
\(\omega=D_0^{-1}[F_{xy}]\) and \(\bar F=D_0^{-1}\sum_x F_{xx}\).
Choose a random permutation of the basis and form \(K\) disjoint
labelled bins of size \(L=\lfloor D_0/K\rfloor\), using the first \(N_0=KL\)
indices. Independently attach fourth-root phases \(\zeta_x\).
The codewords \(L^{-1/2}\sum_{x\in S_i}\zeta_x\ket x\) are always
orthonormal. Their environment blocks with a uniform code reference are
\[
 O_{ij}=(KL)^{-1}\sum_{x\in S_i,\ y\in S_j}
       \zeta_x\overline{\zeta_y}F_{xy}.
\]
Expanding the Frobenius square gives the exact second moment
\begin{align}
 \mathbb E\|O-\one_K/K\otimes\bar F\|_2^2
 &=\frac{D_0-L}{KL D_0(D_0-1)}
       \sum_x\|F_{xx}-\bar F\|_2^2 \notag\\
 &\quad+\frac{N_0-1}{N_0D_0(D_0-1)}
       \sum_{x\ne y}\|F_{xy}\|_2^2 .\label{eq:moment}
\end{align}
For the centered diagonal terms, assume \(D_0\ge\max(K,2)\) and use the
single-index inclusion probability \(L/D_0\), and the pair probability
\(L(L-1)/[D_0(D_0-1)]\).
The off-diagonal phase average retains exactly the equal \emph{ordered}
pair; reversal vanishes because \(\mathbb E\zeta^2=0\).
Every other phase cross term, including diagonal--off-diagonal terms,
vanishes. The ordered pair selection probability is
\(N_0(N_0-1)/[D_0(D_0-1)]\), and \(N_0\ge D_0/2\).
This proves \eqref{eq:moment} and bounds its right side by
\(2\|\omega\|_2^2\). If all blocks are supported on an environment of
dimension \(d_E\), the expected trace-norm discrepancy is at most
\begin{equation}\label{eq:bin}
 \sqrt{2K d_E\|\omega\|_2^2}.
\end{equation}
Also the mean code input is exactly the uniform parent density, by phase
cancellation and uniform basis selection.

\subsection{Select a large type, then remove the analytic cut}
For every \(n\), choose a most probable multinomial type for the three
orthogonal letters in \eqref{eq:witness}; there are at most \((n+1)^3\)
types. Its probability is at least \((n+1)^{-3}\). Every letter probability
is below \(1/2\), so its uniform type-space density \(\pi_T\), of rank \(D_0\),
satisfies
\[
 \pi_T\preceq(n+1)^3\rho^{\otimes n},\qquad
 D_0\ge 2^n/(n+1)^3 .
\]
The first inequality holds eigenvalue by eigenvalue on this type,
since the product source is constant there.

Fix \(\eta>0\). Use the usual spectral typical projectors \(P_B,P_E\) of
\(\tau_B^{\otimes n},\tau_E^{\otimes n}\), selecting eigenvalue words
with surprisal per use within \(\eta\) of the corresponding entropy.
Each omitted weight is at most \(2q^n\) for some \(0\le q<1\):
the surprisal has bounded finite alphabet on positive eigenvalues,
and the two finite exponential-tilt bounds follow from the scalar
moment-generating functions differentiated at zero.
The environment typical rank is at most \(e^{n(S_E+\eta)}\),
and the receiver typical state is bounded by
\(e^{-n(S_B-\eta)}P_B\).
With the actual type input the simultaneous projected mass deficit
is consequently at most \(4(n+1)^3q^n\).
The projectors commute as they act on separate spaces.

Apply \eqref{eq:bin} to the channel cut by \(P_B\otimes P_E\), not to a
postselected experiment. The cut parent receiver density has operator norm
at most \((n+1)^3 e^{-n(S_B-\eta)}\) by the positive type domination
and partial trace; its trace is at most one. The parent purification's
reference--environment Gram matrix has the same nonzero spectrum as this
receiver density. Therefore the mean projected discrepancy is at most
\[
 \sqrt{2K(n+1)^3e^{-n(G-2\eta)}}.
\]
The mean code projection loss equals the cut parent loss, since the mean
code input is \(\pi_T\).
Choose a deterministic phase-bin code for which the sum of projected
decoupling discrepancy and individual projection loss is at most
\[
 t_n=\sqrt{2K(n+1)^3e^{-n(G-2\eta)}}+4(n+1)^3q^n.
\]
Each of the two nonnegative quantities is at most \(t_n\). Replacing the
cut pure vector by the original, uncut output changes its density in
trace norm by at most \(2\sqrt{t_n}\), and partial trace cannot increase
this difference. Normalize the common cut environment target: the
normalization cost is at most its trace deficit
\(4(n+1)^3q^n\le t_n\). For sufficiently large \(n\) the target has
positive trace. Hence the actual, \emph{uncut} reference--environment
density is within trace norm \(2t_n+2\sqrt{t_n}\) of
\(\one_K/K\otimes\tau\) for a density \(\tau\).
No projection, branch herald or success condition occurs in the executed
channel or code.

\subsection{A complete decoder and all lengths}
For normalized positive matrices \(A,B\), let \(X=\sqrt A-\sqrt B\).
The positive and negative parts \(X_+,X_-\) give
\[
 \Tr[\mathrm{sgn}(X)(A-B)]
 =\Tr X^2+2\Tr(X_+\sqrt B)+2\Tr(X_-\sqrt A)\ge\Tr X^2 .
\]
The Hermitian sign is a contraction, so the left side is at most
\(\|A-B\|_1\); this gives the canonical purification overlap
\(\Tr(\sqrt A\sqrt B)\ge1-\|A-B\|_1/2\).
The equality follows by expanding \(A-B=\sqrt A\,X+X\sqrt B\)
and using cyclicity; the inequality uses positivity.
For the actual reference--environment state and its product target,
align the physical receiver purification to the canonical one by
Schmidt decomposition and finite-dimensional isometric extension,
with a discarded ancillary register if necessary.
The canonical product purification contains the Bell vector on the
reference and recovered message. This alignment yields a complete CPTP
decoder whose unconditional squared Bell fidelity is at least
\[
 \big(\max\{0,1-t_n-\sqrt{t_n}\}\big)^2 .
\]
The decoder can equivalently be written by polar decomposition and a
complementary normalized fallback; the finite construction does not need
access to the discarded channel environment. Output eigenbasis
changes used for spectral projectors are conjugated back in the receiver
decoder and cancel in the traced environment Gram.

For any \(0<r<G/\log2\), choose \(\eta>0\) with \(r\log2<G-2\eta\).
Set \(K=2^{\lfloor rn\rfloor}\). Since \(r<1\) by \eqref{eq:G},
for all large \(n\) the selected type contains at least \(\max(K,2)\)
basis vectors. The score \(t_n\) tends to zero, the rate tends to \(r\),
and the encoder and decoder are complete at every sufficiently large
length. For the finitely many smaller lengths use a literal
one-dimensional code with a trace-preserving decoder. This supplies a
physical code sequence for every positive sub-witness rate, including
\(r=.6039\) exactly and an intermediate rate \(r>.6039\).
There is no claim of a code at the witness endpoint.
Together with Theorem~\ref{thm:upper} and Lemma~\ref{lem:conv}, this proves
Theorem~\ref{thm:main}.

\section{Scope and verification}
The proof is self-contained with Appendix~\ref{app:weighted} given
standard finite-dimensional facts and the hypothesis-testing integral
for relative entropy \cite{Frenkel23,HircheTomamichel23} used there.
We cite \cite{prior} for attribution and context only. No theorem from
that preprint is assumed. Section~2.3 gives the terminal reduction and
Appendix~\ref{app:weighted} proves the weighted qubit inequality it uses.
The Lean development includes the corresponding fixed-plane argument.
No arbitrary-dimensional strong additivity, exact regularized value of
\(M_4\), fixed-dimensional all-helper theorem or optimality of the witness
is asserted. In particular the earlier one-\(M_4\) near-additivity bound
with original qubit-environment \emph{platypus} factors is independent
and does not concern the half-damping helper here. Finite four-use additivity
claims are not needed anywhere in the operational comparison.

\paragraph{Formal proof and provenance.}
The formal development includes independently replayed literal source
theorems for the finite-design all-use bound,
the native finite and asymptotic operational converses,
the joint tensor-coordinate factorization, the finite phase-bin coding
bound, and the physical code families at every positive sub-witness rate.
The separate finite-design scalar upper and witness inequality are exact
rational/logarithm certificates. The declaration
\texttt{operational\_superadditivity} takes suprema after adjoining the
zero rate (a size-one code). Its separate-channel condition requires
every bound $R-s$, $s>0$, eventually, precisely the liminf convention.
The product supremum also admits the isometric code in amplitude form.
To see why this adds no rates, write $T$ for the channel isometry times
the encoder, $D_j$ for the decoding Kraus operators, and $e$ for an
environment index. Both Bell scores expand to
\[
 K^{-2}\sum_{e,j}\left|\sum_{i,b}(D_j)_{ib}T_{(b,e),i}\right|^2 .
\]
The encoder has one Kraus operator and the rate limit implies the
liminf bound. The Lean supplement \texttt{BellBridge.lean} proves equality of the
scores and converts each isometric rate into a complete Kraus rate.
Its \texttt{kraus\_superadditivity} gives the strict separation using
only the Kraus predicate and the zero-rate convention. The four
supplementary theorems passed local kernel checking separately from
the eight targets of the protected comparison. The joint supremum uses extended reals, so the lower bound
requires no assumed joint converse. Verification scope is recorded
in the accompanying theorem map.

AI systems contributed substantially to mathematical reasoning,
formalization, proof drafting and agent checks under John Tripodo's
direction. Agent reviews and mechanical proof checks are not human
refereeing; no human proof verification is claimed.

\appendix
\section{Weighted qubit inequality}\label{app:weighted}
We give the flat-reset specialization of the argument in \cite{prior}
so that the use of correlated sectors in Section~2 can be checked here.
Let \(A\) be a random subset of active sites with law \(m_S\) and
\(\alpha_i=\Pr(i\notin A)\). On the active qubits choose arbitrary
joint densities \(\omega_S\), and put
\(E=\sum_S m_S\,\omega_S\otimes(\one/2)^{S^c}\).
For arbitrary \(d_i>0\) we prove
\begin{equation}\label{eq:dual}
 \HH(A)+\sum_i\alpha_i\log d_i-S(E)
 \le\sum_i\log C_i,\qquad
 C_i=\max_{1/2\le x\le1}\{x+d_i\sqrt{x(1-x)}\}.
\end{equation}
The proof uses a two-state estimate to bound an entropy derivative.
We then integrate that derivative with a different weight at each site.

\subsection{A two-state estimate}
For positive definite \(A,B\) on \(\C^d\) (not necessarily normalized) and
\(t>0\) define
\[
 C_t(A,B)=\Tr(A-tB)_+-\one_{t<1}\Tr(A-tB),\qquad
 D(A\Vert B)=\Tr A(\log A-\log B)-\Tr A+\Tr B .
\]
Note \(C_t\ge0\), since \(C_t=\Tr(A-tB)_-\) for \(t<1\).

\begin{lemma}[Integral representation]\label{lem:integral}
For positive definite \(A,B\),
\[
 D(A\Vert B)=\int_0^\infty C_t(A,B)\frac{dt}{t},\qquad
 D(B\Vert A)=\int_0^\infty C_t(A,B)\frac{dt}{t^2}.
\]
\end{lemma}

\begin{proof}
For density matrices this is the hypothesis-testing representation of relative
entropy~\cite{Frenkel23,HircheTomamichel23}. Substitute \(t=1/\gamma\) on
\((0,1)\) and use \(C_t(A,B)=t\,\Tr(B-A/t)_+\) there. Both formulas become
\(D(\rho\Vert\sigma)=\int_1^\infty[\Tr(\rho-\gamma\sigma)_+/\gamma+
\Tr(\sigma-\gamma\rho)_+/\gamma^2]\,d\gamma\) for the appropriate ordered pair.
For general traces, adjoin a scalar block: \(A'=A\oplus(c-\Tr A)\),
\(B'=B\oplus(c-\Tr B)\) with \(c>\max(\Tr A,\Tr B)\). Both sides are additive over
blocks and positively homogeneous, so the identity for \((A',B')/c\) minus the
scalar identity gives the claim. The scalar identity
\(\alpha\log(\alpha/\beta)-\alpha+\beta=\int_0^\infty[(\alpha-t\beta)_+-
\one_{t<1}(\alpha-t\beta)]\,dt/t\) is Taylor's formula with integral remainder
for \(u\log u-u+1\) at \(u=1\). The second formula follows in the same way.
\end{proof}

\begin{lemma}[Classical representation]\label{lem:classical}
Let \(A,B\) be positive definite density matrices. There is a probability measure
\(q\) on \((0,\infty)\) with \(\int r\,dq(r)=1\) such that
\(\Tr(\alpha A-\beta B)_+=\int(\alpha r-\beta)_+\,dq(r)\) for all
\(\alpha,\beta\ge0\). With \(dp=r\,dq\), the classical pair \((p,q)\) satisfies
\(J(A,B)=J(p,q)\), where \(J(A,B)=S(\frac{A+B}2)-\frac12S(A)-\frac12S(B)\) is the
Jensen--Shannon divergence.
\end{lemma}

\begin{proof}
The function \(g(t)=\Tr(A-tB)_+=\max_{0\le P\le\one}\Tr P(A-tB)\) is convex. It
equals \(1-t\) near \(t=0\) and vanishes for large \(t\). Let \(q=g''\) in the
sense of distributions. It is a positive measure with total mass
\(-g'(0^+)=1\) and first moment \(g(0)=1\), and
\(g(t)=\int(r-t)_+\,dq(r)\). For \(\alpha>0\),
\(\Tr(\alpha A-\beta B)_+=\alpha g(\beta/\alpha)\), and the case \(\alpha=0\) is
trivial. Now \(J(A,B)=\frac12D(A\Vert M)+\frac12D(B\Vert M)\) with
\(M=(A+B)/2\). By Lemma~\ref{lem:integral} each term is an integral of positive
parts of nonnegative-coefficient combinations \((1-t/2)A-(t/2)B\) and
\((1-t/2)B-(t/2)A\), plus traces. For \(t>2\) the positive parts vanish. For \(t\le2\) these quantities
are determined by \(g\), and
\(\Tr(-X)_+=\Tr X_+-\Tr X\) handles the second family. The classical pair has the
same \(g\).
\end{proof}

\begin{lemma}[Triangle inequality]\label{lem:triangle}
For positive definite \(A,B,T\) and \(s>0\),
\(C_{s^2}(A,B)\le C_s(A,T)+s\,C_s(T,B)\).
\end{lemma}

\begin{proof}
\(A-s^2B=(A-sT)+s(T-sB)\). The positive-part trace is subadditive, and the trace
corrections agree because \(s^2<1\iff s<1\).
\end{proof}

Let \(f(x)=h\bigl((1-\sqrt{1-4x^2})/2\bigr)\) for \(0\le x\le1/2\). With
\(u=\sqrt{1-4x^2}\) one computes \(f'(x)=4x\operatorname{artanh}(u)/u\ge0\) and
\(f''(x)=4(\operatorname{artanh}(u)-u)/u^3\ge0\), so \(f\) is increasing and
convex.

\begin{proposition}\label{prop:js}
For positive definite density matrices \(A,B\),
\[
 J(A,B)\le\log2-f\Bigl(\tfrac12\Tr\exp\bigl(\tfrac12(\log A+\log B)\bigr)\Bigr).
\]
\end{proposition}

\begin{proof}
Let \(q,p\) be as in Lemma~\ref{lem:classical} and \(b=\int\sqrt r\,dq\le1\) (by
Cauchy--Schwarz). The function \(\varphi(t)=(1+t)/2-\sqrt t\) has
\(\varphi(1)=\varphi'(1)=0\) and \(\varphi''(t)=1/(4t^{3/2})\). Taylor's formula
and Lemma~\ref{lem:classical} give
\[
 1-b=\int\varphi\,dq=\int_0^\infty\frac{C_t(A,B)}{4t^{3/2}}\,dt
 =\int_0^\infty\frac{C_{s^2}(A,B)}{2s^2}\,ds.
\]
For positive definite \(T\), Lemmas~\ref{lem:triangle} and~\ref{lem:integral}
bound this by
\[
 \frac12\int_0^\infty C_s(A,T)\,\frac{ds}{s^2}+\frac12\int_0^\infty C_s(T,B)\,\frac{ds}{s}
 =\frac12\bigl[D(T\Vert A)+D(T\Vert B)\bigr].
\] Choose \(T=\exp(\frac12(\log A+\log B))\).
Then \(\frac12[D(T\Vert A)+D(T\Vert B)]=1-\Tr T\), so \(b\ge\Tr T\).

For the classical pair, the posterior probability of the first hypothesis under
\((p+q)/2\) is \(r/(1+r)\), and \(J(p,q)=\log2-\int h(\frac{r}{1+r})\,
d\frac{p+q}2\). Since \(1-4r/(1+r)^2=((1-r)/(1+r))^2\), we have
\(h(\frac r{1+r})=f(\frac{\sqrt r}{1+r})\). The average of \(\frac{\sqrt
r}{1+r}\) under \((p+q)/2\) is \(b/2\). By Jensen, convexity and monotonicity of
\(f\), \(J(A,B)=J(p,q)\le\log2-f(b/2)\le\log2-f(\frac12\Tr T)\).
\end{proof}
\subsection{A budget for the entropy derivative}
For a positive definite qubit-system density \(\rho\), write
\(P_i H=\frac12\Tr_i H\) and \(G_i(\rho)=\Tr\exp(P_i\log\rho)\).
The Gibbs variational principle gives
\[
 -\log 2-\log G_i(\rho)
 =\min_\omega D((\one_i/2)\otimes\omega\Vert\rho)\ge0 ,
\]
where \(\omega\) ranges over densities on the remaining sites. We claim
\begin{equation}\label{eq:budget}
 S(\rho)\ge\sum_i f(G_i(\rho)).
\end{equation}
Induct on the number of qubits, starting with the empty system. Choose
a Pauli axis \(U\) on site \(i\) perpendicular to the marginal Bloch
vector. Its outcomes are equiprobable with conditional states \(\rho_\pm\).
Writing \(K=(\log\rho+U\log\rho\,U)/2\), the entropy of the pinched
state gives
\[
 S(\rho)-\tfrac12\sum_\pm S(\rho_\pm)
 =\log2-J(\rho,U\rho U)\ge f(\tfrac12\Tr e^K).
\]
For an anticommuting Pauli \(V\), \((K+VKV)/2=\one_i\otimes P_i\log\rho\).
Convexity of trace exponential thus gives \(\Tr e^K\ge2G_i(\rho)\).
For \(j\ne i\), pinching \(i\) maps the family
\((\one_j/2)\otimes\omega\) into itself. Data processing in the
variational formula implies that \(G_j\) can only increase. Its
pinched value is \(\frac12\sum_\pm G_j(\rho_\pm)\) by block diagonality.
Induction on the two conditional states and convexity and monotonicity
of \(f\) now give \eqref{eq:budget}.

\subsection{Interpolation and sector duality}
For each weight \(d>0\) suppress the site index. Choose \(a>0\)
by \(d=1/\sinh a\). Substituting \(x=(1+\tanh y)/2\) and differentiating
shows that \(y=a\) maximizes \(x+d\sqrt{x(1-x)}\), whence
\(C=(e^a+d)/(2\cosh a)\).
For \(0\le t<1\) put \(r=1-t,\ y=a/r,\ z=\tanh y,\ z_0=\tanh a\) and
\[
 L=(2\cosh y)^r,\quad w=L(z/z_0-1),\quad
 \Phi=L+w,\quad c=(\log\Phi)',\quad g=(2\cosh y)^{-1}.
\]
Primes denote time derivatives except on \(f\). Here \(w\ge0\),
\(w(0)=0\), \(\Phi(0)=2\cosh a\), and as \(t\uparrow1\),
\(L\to e^a,\ w\to e^a(1/z_0-1)=d\).
Since \(f(g)=\log(2\cosh y)-yz\), differentiation gives
\[
 (\log L)'=-f(g),\quad c=-f(g)+\frac{y(1-z^2)}{rz},\quad
 K:=w'-cw=L(c+f(g))=\frac{f'(g)}{r g^{r-1}}.
\]
The last equality uses \(g^r=1/L\) and \(gf'(g)=y(1-z^2)/z\).
The convex function \(u\mapsto f(u^{1/r})\) lies above its tangent
at \(g^r\). Consequently \(Kx^r-f(x)\le c\) for \(0\le x\le1/2\).

Given Hermitian \(H\) on all sites, let \(H_S\) be its normalized
partial trace over the complement of \(S\). Define
\[
 W_S=\prod_{i\notin S}w_i,\quad T_S=(\Tr e^{H_S/r})^r,\quad
 \rho_S=e^{H_S/r}/\Tr e^{H_S/r},\quad F=\sum_S W_ST_S.
\]
Differentiation gives \((\log T_S)'=-S(\rho_S)\), and
\(P_iH_S=H_{S\setminus\{i\}}\) gives
\(T_{S\setminus\{i\}}=T_S G_i(\rho_S)^r\) for \(i\in S\).
Reindex each differentiated missing-site weight by adjoining its site
to the subset. Splitting \(\sum_i c_i\) into present and missing
sites and reindexing the latter in the same way gives
\[
 F'-F\sum_i c_i
 =\sum_S W_ST_S\left[-S(\rho_S)+
 \sum_{i\in S}\big(K_iG_i(\rho_S)^r-c_i\big)\right]\le0
\]
by the tangent bound and \eqref{eq:budget}. Thus \(F/\prod_i\Phi_i\)
is nonincreasing. At zero \(F=\Tr e^H\), and at the other endpoint
\(T_S\to e^{\lambda_{\max}(H_S)}\). Taking limits yields
\[
 \sum_S\left(\prod_{i\notin S}d_i\right)e^{\lambda_{\max}(H_S)}
 \le(\Tr e^H)\prod_i C_i.
\]
Finally \(\Tr(EH)=\sum_S m_S\Tr(\omega_S H_S)\le
\sum_S m_S\lambda_{\max}(H_S)\). The finite log-sum inequality
applied to the preceding display bounds
\(\HH(A)+\sum_i\alpha_i\log d_i+\Tr(EH)-\log\Tr e^H\)
by \(\sum_i\log C_i\). Set \(H=\log(E+\varepsilon\one)\)
and let \(\varepsilon\downarrow0\) to obtain \eqref{eq:dual},
including singular densities.

\end{document}